\documentclass[11pt,a4paper]{amsart}
\usepackage[a4paper,textwidth=157mm,textheight=240mm,centering,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta,calc}
\definecolor{GAink}{RGB}{24,53,74}
\definecolor{GAsea}{RGB}{0,108,112}
\definecolor{GAcopper}{RGB}{173,67,24}
\tikzset{
  GA line/.style={draw=GAink,line width=.75pt,line cap=round,line join=round},
  GA light/.style={draw=GAink!46,line width=.37pt},
  GA guide/.style={draw=GAink!55,line width=.42pt,dash pattern=on 2pt off 1.8pt},
  GA point/.style={draw=white,fill=GAink,line width=.45pt},
  GA open/.style={draw=GAcopper,fill=white,line width=1pt},
  GA arrow/.style={-{Stealth[length=4.5pt,width=3.5pt]},line cap=round}
}
\definecolor{ink}{RGB}{17,58,84}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true,
 pdfauthor={Khai-Hoan Nguyen-Dang},
 pdftitle={The Lagarias--Gutkin conjecture, billiards and bicycle curves}]{hyperref}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\osc}{osc}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}

\newcommand{\T}{\mathbb T}
\newcommand{\eps}{\varepsilon}
\newcommand{\ang}{\mathcal A}
\newcommand{\ii}{\mathrm i}
\newcommand{\partitle}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\allowdisplaybreaks[1]
\title[The Lagarias--Gutkin conjecture]{The Lagarias--Gutkin conjecture,\\ billiards and bicycle curves}
\author{Khai-Hoan Nguyen-Dang}
\address{Morningside Center of Mathematics, Academy of Mathematics and Systems Science,
Chinese Academy of Sciences, Beijing, China}
\date{}

\begin{document}
\begin{abstract}
We prove the Lagarias--Gutkin conjecture. More precisely, for $n\ge4$, removing the zeros at $\pm1$ from $(n-1)(X^{n+1}-1)-(n+1)(X^n-X)$ leaves a polynomial that is irreducible over $\Q(\ii)$ after every substitution $X\mapsto X^r$, $r\ge1$. The proof compares a
discriminant estimate with a count of pairs of roots in the same
residue class. In particular, each acute solution of
$\tan(n\theta)=n\tan\theta$ determines the integer $n>1$ uniquely.
For fixed $n$ the solutions and $\pi$ are linearly independent over the algebraic numbers. 

Furthermore, we classify convex $C^1$ billiards with
a prescribed acute angle of reflection and characterize the finite sets of rotation numbers at which Mather's $\beta$-function controls the isoperimetric deficit. For bicycle curves we prove local rigidity at every rational arc fraction in $(0,1/2)$. 
\end{abstract}
\maketitle

\section{Introduction}

A chord of a circle makes equal angles with the tangents at its
endpoints. Gutkin \cite{G93,G} asked which other convex curves have
this property for every chord leaving the boundary at a prescribed
angle $\theta$. For $0<\theta<\pi/2$, such a noncircular table exists
if and only if
\begin{equation}\label{eq:angle}
 \tan(n\theta)=n\tan\theta
\end{equation}
for some integer $n>1$ \cite[\S2.11, Theorem~1]{Tab95},
\cite[Theorem~1]{G}. In tangent angle coordinates, $n$ is a Fourier frequency of
the radius of curvature. To classify the tables at a given angle we must
decide whether two frequencies can satisfy \eqref{eq:angle}
at the same $\theta$.

\subsection{The irreducibility conjecture}
Let $\ang_n$ be the set of solutions of \eqref{eq:angle} in $(0,\pi/2)$,
with both tangents defined. For $n\ge2$ put
\[
 \eps=\eps_n=n\bmod 2,\qquad s=1+\eps,\qquad D=D_n=n-2-\eps .
\]
The substitution $X=e^{2\ii\theta}$ gives the reciprocal polynomial
\begin{equation}\label{eq:P}
 P_n(X)=\frac{(n-1)(X^{n+1}-1)-(n+1)(X^n-X)}
 {s(X-1)^3(X+1)^\eps}.
\end{equation}

\begin{main}\label{thm:power}
For integers $n\ge4$ and $r\ge1$, $P_n(X^r)$ is irreducible over $\Q(\ii)$.
\end{main}

The case $r=1$ over $\Q$ is the conjecture that Lagarias
communicated on behalf of Gutkin at the West Coast Number Theory
Conference. Myerson records it as Problem~93:20 \cite[pp.~2--3]{WC}.
Borisov, Filaseta, Lam and Trifonov \cite[pp.~121--122, Conjecture~3]{BFLT}
date the discussion to 1991. Using the reductions at primes dividing
$n-1,n,n+1$, they proved the conjecture with at most
$O_\eta(T^{4/5+\eta})$ exceptions up to $T$, for every $\eta>0$
\cite[Theorem~4]{BFLT}.

To see the connection with angles, evaluate the numerator of
\eqref{eq:P} at $e^{2\ii\theta}$. The result is
\[
 4\ii e^{\ii(n+1)\theta}\sin^2\theta\,
 \frac{d}{d\theta}\frac{\sin(n\theta)}{\sin\theta}.
\]
Rolle's theorem gives $n-2$ distinct critical points between the
$n-1$ zeros of the quotient in $(0,\pi)$. Together with the triple
zero at $X=1$ these exhaust the degree. The midpoint $\pi/2$ is
critical exactly for odd $n$. At any other critical point
$\cos(n\theta)\ne0$, so \eqref{eq:angle} holds. Thus $|\ang_n|=D_n/2$ and the roots
of $P_n$ are the pairs $e^{\pm2\ii\theta}$ with $\theta\in\ang_n$.
In particular $P_2=P_3=1$. See also \cite[Lemmas~20--21]{BFLT},
\cite[Corollaries~6--7]{G} and \cite[Remark~5.3]{Tab}.

Theorem~\ref{thm:power} now gives \emph{uniqueness of the frequency}.
If $P_n,P_m$ shared a root, irreducibility would force them to
coincide, since both are primitive with positive leading coefficient. Distinct indices of equal positive degree are $n,n+1$
with $n$ even, and their leading coefficients $n-1,n/2$ differ.
This proves Conjectures~1 and 2 of Gutkin \cite[\S8.2]{G}, who
established several special cases and an almost-all result for
pairs \cite[Propositions~6 and 7]{G}. Ferreira
\cite[\S1.7, Lemmas~1.7.6--1.7.7]{Ferreira} also stated disjointness and
the resulting description of smooth ovals. The monotonicity
argument there fixes $k$ in
$n\theta=\arctan(n\tan\theta)+k\pi$. For two frequencies the branch integers need not be the same,
so this comparison alone does not prove disjointness.

\subsection{Arithmetic of the angles}\label{sec:angarith}
The irrationality of $\theta/\pi$ for $\theta\in\ang_n$ is
Gutkin's Conjecture~3 \cite{G} and is stated in
\cite[Theorem~1]{Cyr}. It follows already from Beukers and Smyth
\cite[\S5.6]{BS}, who excluded nonzero critical points of the
Chebyshev polynomial of the second kind at $2\cos(\pi q)$,
$q\in\Q$, in their normalization. See also \cite[Lemma~2]{DS}.

For a direct proof, suppose $\theta\in\ang_n$ and $\xi=e^{2\ii\theta}$
is a root of unity. Then \eqref{eq:P} and the coprimality of $(n-1)/s$ and $(n+1)/s$
show that $s(\xi^{n+1}-1)/(n+1)$ is an algebraic integer.
All its conjugates have modulus at most $2s/(n+1)<1$, so it vanishes.
Then $\xi^{n+1}=\xi^{n-1}=1$, which excludes acute $\theta$.
We obtain a stronger independence statement.

\begin{main}\label{thm:angles}
For every $n\ge4$ the numbers $1$, $\pi$ and the elements of $\ang_n$
are linearly independent over $\overline{\Q}$. The same holds for
$1$, $\pi$ and any two distinct angles from $\bigcup_{n\ge4}\ang_n$.
If $\theta\in\ang_n$ and $a/b\ne0$ is in lowest terms with $b>0$, then
\[
 [\Q(\tan(a\theta/b)):\Q]=bD_n,\qquad
 [\Q(\cos(2a\theta/b)):\Q]=bD_n/2.
\]
\end{main}

For the standard Chebyshev polynomials $T_j,U_j$ of the first and
second kinds, Theorem~\ref{thm:power} also gives the irreducibility of
$(U'_{n-1}(X)/X^\eps)\circ T_r(X)$ over $\Q(\ii)$.
Corollary~\ref{cor:jacobi} gives the equivalent formulation using
Jacobi polynomials.

\subsection{Two chord problems}
For billiards the natural variable is tangent angle. Gutkin's
Fourier criterion \cite[Theorem~1]{G} and the uniqueness of
$n$ imply his conditional classification \cite[Proposition~9 and
Theorem~2]{G}. We extend it to convex $C^1$ boundaries. Up to
similarity all noncircular examples at $\theta\in\ang_n$ have
arclength element
\[
 (1+\lambda\cos nt)\,dt,\qquad 0<\lambda\le1,
\]
in tangent angle $t$. The endpoint $\lambda=1$ has exactly
$C^{1,1/3}$ regularity in arclength. In the regular case this also
answers Gutkin's Question~1 on capillary floating at contact angle
$\pi-\theta$ in every orientation \cite[p.~18 and Theorem~5]{G}.

For $n=4$, the roots $e^{\pm2\ii\delta}$ of $P_4(X)=3X^2+4X+3$
give $\cos(2\delta)=-2/3$ and hence $\delta=\arctan\sqrt5$
(Figure~\ref{fig:tables}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=22mm,y=22mm,baseline=(current bounding box.center),
    font=\small,text=GAink,
    declare function={
      gaX(\u,\a)=sin(\u)+\a*(sin(5*\u)/10+sin(3*\u)/6);
      gaY(\u,\a)=-cos(\u)+\a*(-cos(5*\u)/10+cos(3*\u)/6);}]
  \pgfmathsetmacro{\gaD}{atan(sqrt(5))}
  \def\gaT{10}
  \def\gaL{0.9}
  \def\gaBoundary#1{plot[domain=0:360,samples=241,variable=\u]
      ({gaX(\u,#1)},{gaY(\u,#1)}) -- cycle}
  \draw[GA line,fill=GAsea!4,line width=.95pt] \gaBoundary{\gaL};
  \coordinate (A) at ({gaX(\gaT-\gaD,\gaL)},{gaY(\gaT-\gaD,\gaL)});
  \coordinate (B) at ({gaX(\gaT+\gaD,\gaL)},{gaY(\gaT+\gaD,\gaL)});
  \draw[GA line,GA arrow] ($(A)+({\gaT-\gaD+180}:.38)$)
       -- ($(A)+({\gaT-\gaD}:.70)$);
  \draw[GA line,GA arrow] ($(B)+({\gaT+\gaD+180}:.70)$)
       -- ($(B)+({\gaT+\gaD}:.44)$);
  \draw[GAsea,line width=.72pt] (A) ++({\gaT-\gaD}:.285)
       arc[start angle=\gaT-\gaD,end angle=\gaT,radius=.285];
  \draw[GAsea,line width=.72pt] (B) ++({\gaT+180}:.285)
       arc[start angle=\gaT+180,end angle=\gaT+180+\gaD,radius=.285];
  \node[text=GAsea] at ($(A)+({\gaT-.29*\gaD}:.46)$) {$\delta$};
  \node[text=GAsea] at ($(B)+({\gaT+180+.29*\gaD}:.46)$) {$\delta$};
  \draw[GAcopper,line width=1.1pt] (A)--(B);
  \draw[GAcopper,line width=1.1pt,GA arrow] (A)--($(A)!.57!(B)$);
  \node[above=1pt] at ($(A)!.49!(B)$) {$e^{\mathrm i t}$};
  \fill[GA point] (A) circle[radius=1.95pt] node[left=3pt] {$A$};
  \fill[GA point] (B) circle[radius=1.95pt] node[right=3pt] {$B$};
  \node at (0,1.17) {$\lambda=9/10$};
  \begin{scope}[xshift=69mm]
    \node at (0,1.17) {$\lambda=1$};
    \foreach \t in {0,4,...,356}{
      \draw[GAsea!45,line width=.30pt]
          ({gaX(\t-\gaD,1)},{gaY(\t-\gaD,1)}) -- ({gaX(\t+\gaD,1)},{gaY(\t+\gaD,1)});}
    \draw[GA line,line width=.95pt] \gaBoundary{1};
    \foreach \u in {45,135,225,315}{
      \draw[GA open] ({gaX(\u,1)},{gaY(\u,1)}) circle[radius=2.2pt];}
  \end{scope}
\end{tikzpicture}
\caption{Gutkin tables for $n=4$ and $\delta=\arctan\sqrt5$.
At $A$ and $B$ the tangents make equal angles with the chord.
On the limiting table all 90 chords have this same property.
Circles mark the zeros of $1+\cos 4t$.}\label{fig:tables}
\end{figure}

Theorem~\ref{thm:beta} characterizes equality in the pointwise
inequality of Baranzini, Bialy and Sorrentino \cite{BBS} for
Mather's $\beta$-function. It also gives an exact stability criterion.
For smooth tables of positive curvature and perimeter $2\pi$, the gaps
from equality at a finite set $S\subset(0,1/2)$ control the area
deficit if and only if there is an integral relation
$\sum_{\rho\in S}a_\rho\rho\in\Z$ with $\sum a_\rho$ odd.
In particular the two values at $\rho$ and $2\rho$ suffice for
every $0<\rho<1/4$.

For bicycle curves the variable is arclength. Let $\gamma$ be a
positively oriented closed convex $C^1$ curve of perimeter $2\pi$.
Parametrize by arclength $t$. After a rotation, write
$\gamma'(t)=e^{\ii(t+f(t))}$ with $f$ real, continuous, $2\pi$-periodic
and of mean zero. For $0<\delta<\pi/2$ set
\[
 E_\delta(t)=|\gamma(t+\delta)-\gamma(t-\delta)|^2 .
\]
The chord joins points separated by a fraction $\delta/\pi$ of the
perimeter. If $E_\delta$ is constant, $\gamma$ is called a
\emph{bicycle curve} of rotation number $\delta/\pi$.

Tabachnikov \cite[Theorem~7]{Tab} identified
\eqref{eq:angle} as the condition for infinitesimal flexibility at
the circle. We show that every such deformation is obstructed at
order three when the arc fraction is fixed.

Write $\osc E=\max E-\min E$ and
$\widehat f(j)=(2\pi)^{-1}\int_0^{2\pi}f(t)e^{-\ii jt}\,dt$.
\enlargethispage{.8\baselineskip}
\begin{main}\label{thm:bicycle}
Fix $0<\delta<\pi/2$.
\begin{enumerate}
\item If $\delta/\pi$ is rational, every bicycle curve of this
rotation number with $\|f\|_\infty$ sufficiently small is a circle.
\item Suppose $e^{2\ii\delta}$ is algebraic. There is $A_\delta>0$
with the following property. For $M>0$ let $\Phi(x)$ be the infimum
of $\osc E_\delta$ over all normalized convex $C^1$ curves
as above subject to
\[
 \sum_j|\widehat f(j)|=x,\qquad
 \sum_j e^{A_\delta\log^2(2+|j|)}|\widehat f(j)|\le M.
\]
Then
\[
 \lim_{x\downarrow0}\frac{\Phi(x)}{x^3}
 =\begin{cases}
 \displaystyle\frac{\pi}{2n}\sin^2\delta\,|\cos(n\delta)|\sin^2(n\delta)
   &\text{if }\delta\in\ang_n,\\[4pt]
 +\infty &\text{otherwise}.
 \end{cases}
\]
\end{enumerate}
\end{main}

The infimum is over a nonempty class for small $x>0$.
For instance, $f=x\cos(2t)$ gives a closed curve by half-turn
symmetry and $1+f'>0$ for $x<1/2$. All resonant angles meet the algebraicity hypothesis by
\eqref{eq:P}. In particular, $\osc E_\delta\ge c x^3$ near the circle
at every resonance on any class with
$\sum e^{\tau |j|^\sigma}|\widehat f(j)|$ uniformly bounded for
some $\tau,\sigma>0$. This includes bounded analytic and Gevrey
classes with fixed decay parameters.

\subsection{Method of proof}
The rational irreducibility argument compares two estimates for
the resultant of complementary factors, as in recent work on Legendre
and Jacobi polynomials \cite{Deng}, \cite[\S2]{ND}. Since all roots
lie on the unit circle, it is essential to control the leading
coefficient of a factor. Evaluating at $(n+1)/(n-1)$ shows that
a factor of degree $d$ and positive leading coefficient $a$ satisfies
\[
 \left|d-\frac{n\log a}{\log((n-1)/s)}\right|\le3 .
\]
At a finite prime, only pairs of roots with the same reduction
can contribute to the resultant. Most sides of the Newton polygons
at roots of unity force all their roots into a single factor.
Counting the remaining pairs in Section~\ref{sec:global} gives an
upper bound that is incompatible with the discriminant estimate
for $n\ge144$. For smaller $n$ the same polygons restrict $d$ to
a short table in Section~\ref{sec:compare}.

Section~\ref{sec:powers} treats power substitutions by ramification
and power-sum congruences. In Section~\ref{sec:geometry} the arithmetic
of the angles controls the exact zeros of the Fourier multipliers
for billiards, while simultaneous approximation controls their
behavior at high frequencies. The same multipliers occur in the
linearization of the bicycle problem in Section~\ref{sec:bike}.
Here a lower bound for linear forms in logarithms allows us to
isolate the cubic term at the unique resonant frequency.

\section{The resultant of complementary factors}\label{sec:global}

Fix $n\ge4$ and write $P=P_n$. Set
\[
 A=\frac{n-1}{s},\quad B=\frac{n+1}{s},\quad
 W=A(X^{n+1}-1)-B(X^n-X)=(X-1)^3(X+1)^\eps P .
\]
As $A,B$ are coprime, $W$ and $P$ are primitive. We shall use
\begin{equation}\label{eq:ends}
 P(1)=\frac{n(n^2-1)}{6s\,2^\eps},\qquad
 P(-1)=\frac{n^2-1}{8}\quad\text{if $n$ is odd}.
\end{equation}
These follow by taking the first nonzero Taylor coefficients at the
respective roots of $W$.

If $P$ is reducible, Gauss's lemma gives $P=gh$ in $\Z[X]$
with nonconstant factors $g,h$ of leading coefficients $a,b$,
respectively, where $0<a\le b$. Write $d=\deg g$, so
$\deg h=D-d$. Both factors are reciprocal of even degree, since their roots
come in complex conjugate pairs of modulus one. Moreover $ab=A$ and $(a,b)=1$. Indeed, a common prime
would divide the top two coefficients of $W$.

\subsection{The degree and the leading coefficient}
The identity $W=X^n(AX-B)+BX-A$ suggests evaluating both factors
at $B/A$. At this point the terms of high degree disappear.
\begin{lemma}\label{lem:value}
Put $E=1$ for odd $n$ and $E=n/2$ for even $n$. Then $a\ge2$,
$d\le n/2$ and
\begin{equation}\label{eq:size}
 (AB)^{d/2}\le E a^n,\qquad
 (AB)^{(D-d)/2}\le E b^n,\qquad
 a^{n-1}\le(A+B)^d.
\end{equation}
Moreover $A^d\le E a^n$ and $a^n\le A^{d+3}$.
\end{lemma}

\begin{proof}
Set $F=A^d g(B/A)$ and $F'=A^{D-d}h(B/A)$. Then
\[
 FF'=A^n\frac{B^2-A^2}{(B-A)^3(B+A)^\eps}=A^n E.
\]
These are positive integers. At every prime $p\mid A$ we have
$F\equiv a B^d\bmod p$ and $F'\equiv bB^{D-d}\bmod p$.
Since $(A,E)=(a,b)=1$, it follows that
\begin{equation}\label{eq:F}
 F=a^n L,\qquad F'=b^n E/L,\qquad L\mid E.
\end{equation}
For $t\ge1$ and $|\alpha|=1$ we have
$|t-\alpha|^2=t|1-\alpha|^2+(t-1)^2$. Hence
\[
 (AB)^{d/2}\le (AB)^{d/2}g(1)\le F\le a(A+B)^d .
\]
This proves \eqref{eq:size} by symmetry and excludes $a=1$ since
$d\ge2$ and $AB>E$. From $A^d\le E A^{n/2}$ we obtain $d\le n/2$
by integrality, using $E<A$ for even $n$ and $E=1$ otherwise.
Finally $A^{D-d}\le E b^n$ gives $a^n\le E A^{d+2+\eps}\le A^{d+3}$.
Together with $A^d\le E a^n$ this gives the estimate in the introduction.
\end{proof}

\begin{proposition}\label{prop:lower}
For $R=|\Res(g,h)|$ and $M=E P(1)P(-1)^\eps$ we have
\begin{equation}\label{eq:lower}
 M R\ \ge\ \left(\frac{nAB}{d a^2}\right)^d .
\end{equation}
\end{proposition}
\begin{proof}
At any root $\alpha$ of $W$ we can substitute
$\alpha^n=(A-B\alpha)/(A\alpha-B)$ to obtain
\begin{equation}\label{eq:deriv}
 W'(\alpha)=-\frac{nAB(\alpha-1)^2}{\alpha(A\alpha-B)}.
\end{equation}
Multiplying over just the roots $\alpha$ of $g$ gives
\[
 a^{1-n} R\,|\disc g|\,g(1)^3 g(-1)^\eps
 =\prod_\alpha |W'(\alpha)|
 =(nAB)^d\frac{g(1)^2}{aF}.
\]
Here $\prod_\alpha|g'(\alpha)|=a^{2-d}|\disc g|$ and
$\prod_\alpha|h(\alpha)|=a^{d-D}R$.
By \eqref{eq:F},
\[
 R\,|\disc g|=\frac{(nAB)^d}{a^2 L g(1)g(-1)^\eps}.
\]
Hadamard's inequality on the Vandermonde matrix gives
$|\disc g|\le a^{2d-2}d^d$ since each row has norm $\sqrt d$.
Both $h(1)$ and $h(-1)$ are positive integers. The result follows.
\end{proof}

\subsection{The finite primes}\label{sec:local}

Normalize $v=v_p$ by $v(p)=1$. For $p\mid n(n^2-1)$ let $m$ be
the member of $\{n-1,n,n+1\}$ with greatest valuation, and write
$m=p^e m_0$ with $p\nmid m_0$. The choice is unique even at $2$,
where $e\ge2$ if $n$ is odd.

\begin{proposition}\label{prop:local}
If $p\nmid n(n^2-1)$ then $v_p(R)=0$. Otherwise
\begin{equation}\label{eq:local}
 v_p(R)\le \sum_{j=1}^{e-1}\min\{d,m/p^j\}
 +(e-1)\mathbf1_{\{m=n,\ 2\mid n\}}+d\,\mathbf1_{\{p=2,\ 2\mid n\}} .
\end{equation}
\end{proposition}

In particular, an odd prime occurring just once in $n(n^2-1)$
makes no contribution. The saving for higher powers comes from
counting how many roots can lie closer to a given center than a
root on a specified side of the Newton polygon. We give the local
calculation in detail since we shall also need the ramification
indices of the first sets of roots at $1$ and $-1$.

\partitle{Reduction and choice of centers}
Work over a finite splitting field over $\Q_p$. Represent each root
in homogeneous coordinates $[u:w]$ by an integral pair with a unit
entry. The homogenization of each of $g,h,W$ is a unit times the product
of the corresponding forms $wX-uY$. Indeed each form has nonzero
reduction, so the product is primitive, as is the polynomial.
Thus $v(R)$ is the sum of the valuations of the determinants
$uw'-u'w$ over pairs from $g,h$. Only roots with the same reduction
contribute. In a finite residue class their contribution is
$v(\alpha-\beta)$. Likewise for a simple integral root $\alpha$ of
$W$, differentiation gives
\begin{equation}\label{eq:dist}
 v(W'(\alpha))=\sum_{\substack{\beta\ne\alpha\\
                   \bar\beta=\bar\alpha}}v(\alpha-\beta),
\end{equation}
with multiplicities. This formula includes the case $p\mid A$,
since a linear form reducing to a nonzero multiple of $Y$ contributes
a unit at $(\alpha,1)$.

If $p\nmid n(n^2-1)$ then $p\ge5$ and $AB(B^2-A^2)$ is a unit.
Neither $0$ nor $B/A$ is a root modulo $p$. By \eqref{eq:deriv}
only $1$ can be multiple, and \eqref{eq:ends} shows that its
multiplicity is exactly three. Thus the reduction of $P$ is separable.

For the remaining primes put $Q=X^{m_0}-1$. Up to a nonzero
scalar the affine reduction of $W$ is
\begin{equation}\label{eq:reduction}
 XQ^{p^e}\quad(m=n-1),\qquad (X+1)Q^{p^e}\quad(m=n),\qquad
 Q^{p^e}\quad(m=n+1).
\end{equation}
In the first case $0$ and infinity are simple. In the middle case
with odd $n$ the extra root $-1$ is simple. All other classes are
centered at roots of unity $\zeta^{m_0}=1$ in an unramified extension.
Each contains $p^e$ roots of $W$, except for the class of $-1$ when
$m=n$ and $n$ is even, which contains $p^e+1$. At $2$ this last
class is centered at $1$.

\subsection{Newton polygons}
Write $W(\zeta(1+Y))=\sum c_jY^j$. Direct expansion gives
\[
\begin{array}{c|cc}
 m & s c_0 & s c_1\\ \hline
 n-1 &(n-1)(\zeta^2-1)&(n^2-1)(\zeta^2-\zeta)\\
 n & 2n(\zeta-1)& n(n+1)(\zeta-1)\\
 n+1 &(n+1)(\zeta-\zeta^{-1})&
 (n+1)(n-1-n\zeta^{-1}+\zeta)
\end{array}
\]
and, for $j\ge2$,
\begin{equation}\label{eq:coeff}
 c_j=\frac{\zeta^n}{s}\binom{n+1}{j}
         ((n-1)\zeta-(n+1)+j)
 =\zeta^n\left(A\zeta\binom{n+1}{j}-B\binom nj\right).
\end{equation}
We use the lower Newton polygon. A side of slope $-u$ and
horizontal length $l$ counts $l$ roots with $v(\alpha-\zeta)=u$.
Indeed $\min_j(v(c_j)+ju)$ is additive on products by Gauss's lemma
after scaling $Y$ by an element of valuation $u$. Factoring into
linear factors, the drop in slope at $u$ counts just these roots.
We need only $u>0$ and count roots equal to the center separately.

In particular a side of slope $-1/l$ and length $l$ gives $l$ roots
with $v(\alpha-\zeta)=1/l$. They form a single orbit over
$\Q_p(\zeta)$. Indeed this base field is unramified and the
ramification index of any such root is divisible by $l$, while all
its conjugates lie on the same side. Thus both the local degree
and the ramification index equal $l$. If these are roots of $P$
they must all belong to the same factor.

\partitle{Odd primes}
Except when $m=n$ and $\zeta=-1$, the successive vertices are
\begin{equation}\label{eq:odd}
 (r,e),\qquad (p^i,e-i)\quad(1\le i\le e).
\end{equation}
Here $r$ is the multiplicity of the center in $W$, namely $3$ at
$1$, $1$ at $-1$ for odd $n$, and $0$ otherwise. Omit the first
point when $r=p=3$. The initial heights follow from the table and
the cubic coefficient $n(n^2-1)/(6s)$ at $1$, of valuation $e-1$
when $p=3$. For $2\le j\le p^e$,
\[
 v(c_j)\ge e-v(j(j-1)),\qquad v(c_{p^i})=e-i .
\]
To see this, recall that $\binom{m-1}{l}$ is a unit for $0\le l<p^e$,
by the product formula. For $m=n+1$ factor $m/j$ out of
$\binom{m}{j}$ in \eqref{eq:coeff}. The bracket at $p^i$ reduces
to $-2\zeta$. For $m=n$ factor $n(n+1)/(j(j-1))$ out of
$\binom{n+1}{j}$. The bracket then reduces to $-\zeta-1$ at $p^i$.
For $m=n-1$ use the second expression in \eqref{eq:coeff}. The
first term has valuation at least $e$, and the second has valuation
$e-v(j(j-1))$. These bounds place the intermediate points on or
above \eqref{eq:odd}, since neither $j$ nor $j-1$ is divisible by
$p^{i+1}$ for $p^i<j<p^{i+1}$.

For $m=n$ and $\zeta=-1$ we have even $n$ and vertices
\begin{equation}\label{eq:exceptional}
 (0,e),\qquad (p^i+1,e-i)\quad(1\le i\le e).
\end{equation}
The bracket is $j-2n$, of valuation at least $v(j)$ for
$2\le j\le p^e+1$. Hence $v(c_j)\ge e-v(j-1)$, with equality at
$p^i+1$.

\partitle{The prime $2$ for even $n$}
Now $m=n$. At $1$ the vertices are $(2^i+1,e-i)$ for $1\le i\le e$,
starting after the triple zero. Indeed the bracket $j-2$ gives
\[
 v(c_j)\ge
 \begin{cases}
 e-v(j-1)&j\ \text{odd},\\
 e+1-v(j)&j\ \text{even}
 \end{cases}
 \qquad(3\le j\le2^e+1),
\]
with equality at $2^i+1$. Both bounds are at least $e-i$ for
$2^i+1\le j<2^{i+1}+1$.
At $\zeta\ne1$ the vertices are $(0,e+1)$ and
$(2^i,e-i)$ for $1\le i\le e$. Here $v(c_1)=e$ and the preceding
calculation for $m=n$ at odd primes works for $j\ge2$ since
$\bar\zeta\ne1$. The first side gives two roots of distance
valuation one, which may belong to different factors.

\partitle{The prime $2$ for odd $n$}
Here $m=n\pm1$ and $e\ge2$. The polygon starts at $(0,e-1)$
if $\zeta\ne1$ and at $(3,e-1)$ if $\zeta=1$. It continues through
\[
 (2^i,e-i)\quad (2\le i\le e),
\]
allowing collinear points. In fact $v(c_1),v(c_2)\ge e-1$, and at
$1$ the cubic term has valuation $e-1$. For $3\le j\le2^e$ we have
$v(c_j)\ge e-v(j(j-1))$, with equality at $2^i$ for $i\ge2$.
For $m=n+1$, $\binom mj$ has valuation $e-v(j)$, and at even
$j$ the bracket in \eqref{eq:coeff} is even, of valuation one if
$4\mid j$. At odd $j$ the loss of one from $s=2$ is covered by
$v(j-1)$. For $m=n-1$ use $v(A)=e-1$, $v(B)=0$ and
$v(\binom nj)=e-v(j(j-1))$ for $2\le j\le2^e$.

At $1$ the side from $3$ to $4$ accounts for $-1$. Thus neither
factor of $P$ has a root here through abscissa $4$. At $\zeta\ne1$
the first four roots belong to a single factor when $e=2$. For
$e\ge3$ the points at $0,4,8$ are collinear, of slope $-1/4$.
Here every orbit has size divisible by four. Thus the eight roots
lie in one factor or split four and four. See Figure~\ref{fig:polygon}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=7mm,y=7.6mm,font=\small,text=GAink]
  \foreach \h in {1,2,3,4}{
    \draw[GAink!15,line width=.32pt] (0,\h)--(16,\h);
    \draw[GA light] (-.095,\h)--(0,\h);
    \node[left=2pt] at (0,\h) {$\h$};}
  \draw[GA line,GA arrow,line width=.51pt] (0,0)--(17,0) node[right=1pt] {$j$};
  \draw[GA line,GA arrow,line width=.51pt] (0,0)--(0,4.85)
      node[left=3pt] {$v_2(c_j)$};
  \foreach \j in {0,...,16}{\draw[GA light] (\j,0)--(\j,-.09);}
  \foreach \j in {0,4,8,12,16}{\node[below=2pt] at (\j,0) {$\j$};}
  \draw[GA guide] (4,0)--(4,2) (8,0)--(8,1);
  \foreach \j/\h in {1/4,2/3,3/3,5/2,6/3,7/3,9/1,
                      10/3,11/3,12/2,13/2,14/3,15/3}{
    \fill[GAink!72] (\j,\h) circle[radius=1.38pt];}
  \draw[GAcopper,line cap=round,line width=1.15pt] (0,3)--(8,1);
  \draw[GAsea,line cap=round,line width=1.15pt] (8,1)--(16,0);
  \node[text=GAcopper,above=2pt,fill=white,inner sep=1pt] at (6.18,1.52) {$-1/4$};
  \node[text=GAsea,above=2pt,fill=white,inner sep=1pt] at (12,.53) {$-1/8$};
  \foreach \j/\h in {0/3,8/1,16/0}{
    \draw[GA point] (\j,\h) circle[radius=2.35pt];}
  \draw[GA open] (4,2) circle[radius=2.25pt];
\end{tikzpicture}
\caption{The $2$-adic Newton polygon at $\zeta^2+\zeta+1=0$
for $n=49$, restricted to negative slopes. The point $(4,2)$ lies
inside one side. Eight roots satisfy $v_2(\alpha-\zeta)=1/4$.}\label{fig:polygon}
\end{figure}

\subsection{Counting pairs}
\begin{proof}[Proof of Proposition~\ref{prop:local}]
Index each side by the power $p^i$ in its right endpoint.
For a center $\zeta$ let $d_\zeta$ count the roots of $g$ in its
class, and let $\eta_\zeta$ be $1$ if the class has size $p^e+1$
and $0$ otherwise. Count only pairs of roots of $P$.

Consider a side of index $i\ge2$ and length $l=p^{i-1}(p-1)$
of slope $-1/l$. All its roots lie in the same factor. Each
earlier root of the other factor contributes exactly $l(1/l)=1$
against the side, since it is strictly closer to the center.
There are at most $p^{i-1}+\eta_\zeta$ earlier roots. If the side
belongs to $h$, we count at most $d_\zeta$ of them. If it belongs
to $g$, then $d_\zeta\ge l\ge p^{i-1}$. In either case the
contribution at index $i$ is at most
$\min(d_\zeta,p^{i-1})+\eta_\zeta$. Summing over the $m_0$ centers gives
\begin{equation}\label{eq:budget}
 \min(d,m_0p^{i-1})+\mathbf1_{\{m=n,\ 2\mid n\}} .
\end{equation}
For odd $p$ the initial side, when present, has no internal pairs
between factors. Summing \eqref{eq:budget} with $j=e-i+1$ therefore
proves \eqref{eq:local} at these primes.

At $2$ and even $n$, consider the first two roots at $\zeta\ne1$.
For either root $\alpha$, \eqref{eq:deriv} gives $v(W'(\alpha))=e$.
Later sides account for $e-1$ in \eqref{eq:dist}, so the two roots
have mutual distance valuation one. At most $d$ such pairs split.

At $2$ and odd $n$, it remains to treat the side of length eight at
$\zeta\ne1$. Here $v(W'(\alpha))=e-1$ by \eqref{eq:deriv} since
exactly one of $A,B$ has valuation $e-1$. Later sides account for
$e-3$, leaving a total valuation of two for the other seven roots. In a split, three
roots in the same factor as $\alpha$ contribute at least $1/4$
each. Summing over the four $g$-roots bounds the total across the
split by $4(2-3/4)=5$. The collinear segments ending at $4$ and
$8$ replace the ordinary sides of indices $2$ and $3$.
Since $d_\zeta\ge4$ in a split,
\[
 5\le \min(d_\zeta,2)+\min(d_\zeta,4).
\]
Thus the two contributions allowed in \eqref{eq:budget}, taken
together, suffice even here. This completes the dyadic count.
\end{proof}

\section{Irreducibility over the rationals}\label{sec:compare}

\begin{theorem}\label{thm:base}
The polynomial $P_n$ is irreducible over $\Q$ for every $n\ge4$.
\end{theorem}

\begin{proof}
Suppose $P=gh$ as in Section~\ref{sec:global}. We first treat
$n\ge144$. Put $H=\log n$, $t=d/(n+1)$ and
$e_p=\max_{m\in\{n-1,n,n+1\}}v_p(m)$. By Lemma~\ref{lem:value},
\begin{equation}\label{eq:log}
 0<t\le\tfrac12,\qquad
 \log a\le(t+7/(2n))\log A
 \le t(H-\log s)+\frac{7H}{2n}.
\end{equation}
Since $H/n$ decreases, $tH>0.57$ if $a=2$ and $tH>0.97$ if $a\ge3$.

\partitle{Comparison}
The middle term in \eqref{eq:local} contributes at most
$(1-\eps)H$ to $\log R$. By \eqref{eq:ends},
$M\le n^{4+\eps}/\kappa_n$, where $\kappa_n=12$ for even $n$ and $192$
for odd $n$. Thus \eqref{eq:lower} and \eqref{eq:local} give
\[
 d\log\frac{nAB}{da^2}
 \le 5H-\log \kappa_n+(1-\eps)d\log2+(n+1)
 \sum_{p\in S}\log p\sum_{j=1}^{e_p-1}\min(t,p^{-j}).
\]
Here $S$ consists of all primes, with $2$ omitted when $a=2$.
Indeed, in this case $(a,b)=1$ implies $n\equiv5\bmod8$, so
$e_2=2$. The class of $1$ contains no roots of $P$, and at each
other center the sole side has slope $-1/4$ and length four.
Hence $v_2(R)=0$.

Only primes with $e_p\ge2$ enter the double sum. For such a prime
subtract $2\lambda$ from the first term of its inner sum and
$\lambda$ from each later term, for a total of $e_p\lambda$.
Bounding the remainder by its positive terms gives
\[
 C_\lambda(t)=\sum_{p\in S}\log p
 \left[(\min(t,p^{-1})-2\lambda)_+
 +\sum_{j\ge2}(\min(t,p^{-j})-\lambda)_+\right],
 \qquad u_+=\max(u,0).
\]
This sum is finite for $\lambda>0$. Using
$nAB/d=n^2(1-1/n)/(s^2t)$ and $\log(1-1/n)\ge-1/(n-1)$, we obtain
\begin{equation}\label{eq:test}
 t\bigl(2H-2\log a-\log(4t)+(1-\eps)\log2\bigr)
 -\frac{5H-\log \kappa_n}{n+1}-\frac{t}{n-1}
 \le\lambda\sum_{p\in S}e_p\log p+C_\lambda(t).
\end{equation}
The sum of $e_p\log p$ is less than $3H$ since $\prod p^{e_p}$
divides $n(n^2-1)$. For $a=2$ it is less than $3H-3\log2$,
as $8\mid n(n^2-1)$ and $2\notin S$.

For small $t$ take $\lambda=t/2$. Then all terms with $j=1$
disappear. Writing $Y=2/t$ and
$J(z)=\sum_{p\in S,\,j\ge2,\,p^j\le z}\log p$, we have
\[
 C_{t/2}(t)=Y^{-1}\int_1^2 J(Y/u)\,du .
\]
Indeed each prime power contributes the length
$(\min(2,Y/p^j)-1)_+$ before multiplication by $(\log p)/Y$.

\partitle{The case $a=2$}
Here $A^d\le2^n$ and $A\ge72$, so $t<1/6$. For $z\ge3$ there
are at most $\sqrt z/2$ odd primes up to $\sqrt z$, each contributing
at most $\log(z/3)$ to $J(z)$. Maximizing $\log(z/3)/\sqrt z$
gives $J(z)\le z/(\sqrt3\exp(1))$, also valid below $3$.
Since $(5H-\log192)/(n+1)+t/(n-1)<0.137$, \eqref{eq:test} gives
\[
 0.148<\tfrac12 tH-t\log(4\sqrt2\,t)-0.137
 < C_{t/2}(t)\le\frac{\log2}{\sqrt3\exp(1)}<0.148 .
\]

\partitle{The case $a\ge3$}
By \eqref{eq:log} and \eqref{eq:test}, since
$2t^2\log s+(1-\eps)t\log2\ge2t^2\log2$,
\[
 (2t(1-t)-3\lambda)H-t\log(4t)-\mathcal E<C_\lambda(t),
 \quad
 \mathcal E=\frac{5H-\log12}{n+1}+\frac{7tH}{n}
             +\frac{t}{n-1}-2t^2\log2 .
\]
If $t\le1/8$ then $H>0.97/t\ge7.76$, so $\mathcal E<9H/n<0.04$.
For $z\ge8$,
\[
 J(z)\le\tfrac12(\sqrt z+1)\log(z/2)<0.36z
\]
by $\log(z/2)/\sqrt z\le\sqrt2/\exp(1)$. Thus
$C_{t/2}(t)<0.36\log2<0.25$, while the left side for $\lambda=t/2$
exceeds $0.97(1/2-2t)+t\log2-0.04>0.28$.

Let $1/8\le t\le1/2$. Now
$\mathcal E<0.155+0.25t-2t^2\log2<0.17$.
Take $\lambda=1/20$. Since $H>\max(4.85,0.97/t)$,
\[
 L(t):=(2t(1-t)-0.15)\max(4.85,0.97/t)-t\log(4t)-0.17
       < C_{1/20}(t).
\]
Only $q=p^j\in\{2,3,5,7,4,8,9,16\}$ contribute.
Bounding $\min(t,1/q)$ by $t$ for $q=2,3,4,5$ and by $1/q$
otherwise gives a line of slope $\log60$ and intercept below $-0.16$.
Using $1/q$ throughout gives the second bound in
$C_{1/20}(t)<\min(4.1t-0.16,1.05)$.
On either side of $0.2$ the function $L$ is concave. Its values at
$1/8,0.2,0.3,0.5$ exceed $0.44,0.69,1.08,1.17$, respectively.
Comparison with the line up to $0.3$ and the constant thereafter
gives a contradiction. All decimal bounds can be checked by reducing
logarithms to $1\le u\le2$ and using
$\log u=2\sum_{k=0}^{11}v^{2k+1}/(2k+1)+r$, where
$v=(u-1)/(u+1)$ and $0\le r\le2v^{25}/(25(1-v^2))$.

\partitle{Small indices}
It remains to treat $n<144$. Since $A=ab$ has at least two
distinct prime divisors, $n\ge13$. Also $d\ge4$ by
$2^{n-1}>(2n)^2$ and \eqref{eq:size}. Let $N$ be the odd member
of $\{n,n+1\}$. For each prime $p\mid N$ all sides meeting roots
of $P$ have lengths divisible by $p$, except possibly the first
side at $1$, of length $p-3$ (absent for $p=3$). Each side belongs
to one factor. Hence
\[
 d\equiv0\ \text{or}\ -3\pmod p\qquad(p\mid N).
\]
For $N=p^e$ only the center $1$ occurs for $P$. When $e=1$,
one side accounts for all $N-3$ roots. When $e\ge2$, the last
side has length $N-N/p>N/2$, so $d\le N/p-3$.

Here are the $27$ pairs left by these tests. For each odd composite
$N$ in $[13,143]$, take the even $d\in[4,N/2]$ for which
$\prod_{p\mid N}p$ divides $d(d+3)$, with the extra bound
for prime powers.
\begin{center}\small
\begin{tabular}{@{}rl@{\qquad}rl@{\qquad}rl@{\qquad}rl@{}}
\hline
$N$&$d$&$N$&$d$&$N$&$d$&$N$&$d$\\
\hline
27&6&65&10&115&20&125&10,12,20,22\\
45&12&75&12,30&117&36&135&12,30,42,60\\
49&4&81&6,12,18,24&119&14&143&52\\
55&22&99&30&121&8\\
63&18&105&42\\
\hline
\end{tabular}
\end{center}
For each entry try $(n,\nu)=(N,1),(N-1,-1)$, discarding prime powers $A$.
For odd $p\mid N+\nu$ the initial lengths at $1,-1$ are $p-3,p-\nu$,
omitting zero. Hence $d\equiv0,-3,-\nu,-3-\nu\bmod p$.
This leaves $(n,d)=(49,4),(64,10),(125,20)$. The first two
contradict $a^{n-1}\le(A+B)^d$, since $2^{48}>49^4$ and
$3^{63}>128^{10}$, with $a$ odd for even $n$. For $n=125$ take
$p=31\mid n-1$. Apart from the two simple projective roots at
$0,\infty$, the four sides have lengths $28,30,31,31$.
No subcollection gives degree $20$.
\end{proof}

\section{Power substitutions and the arithmetic of the angles}\label{sec:powers}

Fix a root $\alpha=e^{2\ii\theta}$ of $P_n$, with $\theta\in\ang_n$.
Write $K=\Q(\alpha)$, $t=\alpha+\alpha^{-1}$ and $K^+=\Q(t)$.
Complex conjugation fixes $K^+$, and $[K:K^+]=2$ since $\alpha$
is nonreal and satisfies $X^2-tX+1=0$. Thus $[K^+:\Q]=D/2$.

\begin{lemma}\label{lem:nonunit}
For every prime $q\mid A$, exactly one inverse pair of roots of $P_n$
has nonzero $q$-adic valuations. Both roots belong to $\Q_q$, and
their valuations are $v_q(A)$ and $-v_q(A)$.
\end{lemma}
\begin{proof}
Modulo $q$ the term $-B(X^n-X)$ gives a simple zero at the origin
and a simple zero at infinity. Hensel's lemma lifts both, and
reciprocity pairs them. At a root of positive valuation the constant
and linear terms of $W$ must have the same valuation.
\end{proof}

\subsection{The two square classes}
\begin{lemma}\label{lem:square}
The classes of $2-t$ and $2+t$ in $(K^+)^\times/((K^+)^\times)^2$
are independent. Consequently $\ii\notin K$, and neither $\alpha$ nor
$-\alpha$ is a square in $K$.
\end{lemma}
\begin{proof}
Fix $\zeta\in\{1,-1\}$. Suppose the polygon at $\zeta$ for
an odd prime $p$ has a side of even length $l$ and slope $-1/l$
consisting of roots of $P_n$. By Theorem~\ref{thm:base} we may
embed $K$ into $\overline{\Q}_p$ with $\alpha$ on this side.
Then $L=\Q_p(\alpha)$ is totally ramified of degree $l$.
Inversion preserves the side since
$v_p(\alpha^{-1}-\zeta)=v_p(\alpha-\zeta)$. Thus $\alpha^{-1}$
is a distinct conjugate of $\alpha$ over $\Q_p$. The automorphism of $L$ carrying $\alpha$ to $\alpha^{-1}$ fixes $t$. Since $\alpha^2-t\alpha+1=0$, we have
$[L:\Q_p(t)]=2$. Hence $\Q_p(t)$ is totally ramified of degree $l/2$.
As
\[
 2-\zeta t=-\zeta\,(\alpha-\zeta)^2/\alpha ,
\]
the valuation $v_p(2-\zeta t)=2/l$ becomes one under the
integer normalization on $\Q_p(t)$, whereas $2+\zeta t$ is a unit.

Some prime $p\ge5$ divides $n(n^2-1)$. Otherwise for even $n$ the
neighbors would be positive powers of $3$ differing by two. For
odd $n$ we would have a power of $3$ between two powers of $2$
differing by two, forcing $n=3$. Use \eqref{eq:odd} at $1$, with
$l=p-3$. This detects the class of $2-t$.

For $-1$, take any odd prime dividing $n$ if $n$ is even, or
$n+1$ if $n$ is odd. The respective lengths are $p+1$ and $p-1$
by \eqref{eq:exceptional} and \eqref{eq:odd}. If there is no such
prime, $n$ or $n+1$, respectively, is a power of two, and
$A\equiv3\bmod4$. Choose $q\mid A$ with $v_q(A)$ odd.
Lemma~\ref{lem:nonunit} gives a place with $K^+_v=\Q_q$ and
$v_q(2+t)=-v_q(A)$. At this place both valuations are odd. Together with the
parity vector $(1,0)$ at the first place, this proves independence
also in the power-of-two case.

Now $K=K^+(\sqrt{t^2-4})$, so $\ii\in K$ would imply that
$(2-t)(2+t)$ is a square in $K^+$. If $y^2=\pm\alpha$ in $K$, then
$|y|=1$ and $y+y^{-1}\in K^+$ has square $2\pm t$.
\end{proof}

\subsection{Odd powers}
The gap between the two pairs of nonzero coefficients of $W$
determines its initial power sums. If a root of $P$ were a $p$th
power in its own field, these sums would satisfy a congruence
one power of $p$ stronger than usual. We detect the contradiction
at the first multiple of $p$ that crosses the gap.

\begin{lemma}\label{lem:odd}
For every odd prime $p$, the element $\alpha$ is not a $p$th power in $K$.
\end{lemma}
\begin{proof}
Suppose $\alpha=\beta^p$ with $\beta\in K$. Lemma~\ref{lem:nonunit}
shows that $p\mid v_q(A)$ for every $q\mid A$. Indeed we may send $\alpha$ to the nonunit in $\Q_q$ by
irreducibility, so the same embedding sends $\beta$ to $\Q_q$.
In particular $A\ge2^p$ and $p<n$.

If $p\mid A$, then $e=v_p(n-1)\ge p$. At $1$ in \eqref{eq:odd}
the first side after the triple root has length $l=p-3$ for
$p\ge5$. For $p=3$ it joins $(3,e-1)$ to $(9,e-2)$, so $l=6$.
Choose a completion of $K$ from this side. It has ramification index $l$ and $v_p(\alpha-1)=1/l$.
Then $\beta$ reduces to $1$, so $v_p(\beta-1)\ge1/l$. The other
factor $1+\beta+\cdots+\beta^{p-1}$ of $\alpha-1$ reduces to zero,
contradicting $v_p(\alpha-1)=1/l$.

Suppose $p\nmid A$. Let $S_j$ be the power sums of the roots of
$W$, with multiplicity. Since $\Q(\beta)=K$, the conjugates of $\beta$, together with
three copies of $1$ and $\eps$ copies of $-1$, form a Galois-stable
multiset of $p$-integral numbers whose $p$th powers are the roots
of $W$. Their monic polynomial belongs to $\Z_p[X]$.

For the power sums $T_j$ of any monic polynomial over $\Z_p$ we use
the $p$-adic form of J\"anichen's congruence
\cite{Ja}, \cite[p.~433, II.1, (4)]{Schur},
\[
 T_{pj}\equiv T_j\pmod{p^{1+v_p(j)}}\qquad(j\ge1).
\]
Indeed, by matching coefficients successively, write the reciprocal
polynomial formally as $\prod_{l\ge1}(1-b_lX^l)$ with $b_l\in\Z_p$.
Logarithmic differentiation gives $T_j=\sum_{l\mid j} l b_l^{j/l}$.
In $T_{pj}-T_j$ the new divisors are multiples of $p^{1+v_p(j)}$.
For $l\mid j$ the difference $b_l^{pj/l}-b_l^{j/l}$ is divisible by
$p^{1+v_p(j/l)}$ by Fermat's congruence and repeated powering by $p$.
In our case $S_j=T_{pj}$, so applying the congruence at $pj$ gives
\begin{equation}\label{eq:schur}
 S_{pj}\equiv S_j\pmod {p^{2+v_p(j)}}.
\end{equation}

Put $u=B/A$. The reciprocal polynomial with constant term one is
$1-uX+uX^n-X^{n+1}$. Taking its negative formal logarithm, whose
$X^k$ coefficient is $S_k/k$, gives
\[
 S_k=
 \begin{cases}
 u^k & k<n,\\
 u^k-ku & k=n,\\
 u^k-k(u^2-1)u^{k-n-1} & n<k<2n.
 \end{cases}
\]
Indeed the first correction to $-\log(1-uX)$ modulo $X^{2n}$ is
$-X^n(u-X)/(1-uX)$. By \eqref{eq:schur}, $u^p\equiv u\bmod p^2$.
Raising to the $j$th power yields
$u^{pj}\equiv u^j\bmod p^{2+v_p(j)}$, since each powering by $p$
raises the precision by at least one.

Take $k=pj$ to be the first multiple of $p$ at least $n$. Then
$j<n$ and $k<2n$, so \eqref{eq:schur} forces $S_k\equiv u^k$
modulo $p^{2+v_p(j)}$. If $k=n$, then $u$ is a unit. If $k>n$,
then $p\nmid n$, so $u^2-1=4n/(n-1)^2$ is a unit. Moreover,
$p\mid B$ would force $k=n+1$, making the exponent of $u$ in
the correction zero. In every case
$v_p(S_k-u^k)=v_p(k)=1+v_p(j)$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:power}]
Put $F=K(\ii)$. Then $[F:\Q(\ii)]=D$ by Lemma~\ref{lem:square}.
For an odd prime $p$, a relation $\alpha=y^p$ in $F$ would give
$\alpha^2\in K^p$ by the norm, contrary to Lemma~\ref{lem:odd}.
If $\alpha=(x+\ii y)^2$ with $x,y\in K$, then $xy=0$ and
either $\alpha$ or $-\alpha$ is a square in $K$, also impossible.
Since $-1$ is a $p$th power in $F$ for every prime $p$, neither
$\alpha$ nor $-\alpha$ is such a power.

We prove $X^r-\alpha$ irreducible over $F$ by induction. If $p\mid r$
is prime and $y^{r/p}=\alpha$, the induction hypothesis gives
$[F(y):F]=r/p$ and $N_{F(y)/F}(y)=\pm\alpha$. Hence $y$ is
not a $p$th power in $F(y)$. Over any field of characteristic zero,
a factor of $X^p-y$ of degree $0<j<p$ would make $y^j$ a $p$th
power by multiplying its roots, and hence so would be $y$.
The tower law now gives the claim. If $z^r=\alpha$, then $F\subset\Q(\ii,z)$ and
$[\Q(\ii,z):\Q(\ii)]=rD=\deg P_n(X^r)$.
\end{proof}

\subsection{Heights and angle degrees}
Let $\theta_1,\ldots,\theta_{D/2}$ be the elements of $\ang_n$ and
put $\alpha_j=e^{2\ii\theta_j}$. Write $h$ for the absolute
logarithmic Weil height.

\begin{proposition}\label{prop:height}
For all integers $u_j$,
\[
 h\left(\prod_j\alpha_j^{u_j}\right)
       =\frac{\log A}{D}\sum_j |u_j|.
\]
\end{proposition}
\begin{proof}
There is no archimedean contribution. Away from $A$ every root is
a unit since the leading and constant coefficients coincide. At
$q\mid A$, average $\max(0,-v_q(\,\cdot\,))$ over all embeddings
of a splitting field into $\overline{\Q}_q$. At each embedding
only one inverse pair has nonzero valuation. Each $\alpha_j$ is
sent to each of the two nonunits in Lemma~\ref{lem:nonunit} with
frequency $1/D$ by transitivity. Thus the contribution at $q$ is
$(\log q)v_q(A)\sum_j|u_j|/D$. Summation proves the formula.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:angles}]
Start with a rational relation among $\pi$ and the angles at a
fixed index. Clear denominators, multiply by $2\ii$ and exponentiate.
Proposition~\ref{prop:height} forces every angle coefficient to vanish.
The coefficient of $\pi$ must then vanish too. In particular
the conjugates of a root $\alpha$ remain distinct after raising to any nonzero integral power, so
$\Q(\alpha^a)=\Q(\alpha)$ for $a\ne0$.

For two distinct indices a dependence involving both angles would
give equality of nonzero powers of two roots. Their degrees must
agree, hence the indices are $n,n+1$ with $n$ even. But their
leading coefficients $n-1$ and $n/2$ are coprime, and a prime
dividing the former detects the first power by
Lemma~\ref{lem:nonunit} while the second is a unit at every place
above it. This proves rational independence in both assertions.
Baker's theorem \cite[Theorem~2.1]{Baker} applied to $\ii\pi$
and the corresponding logarithms $2\ii\theta$ yields independence
over $\overline{\Q}$ even after adjoining $1$. Multiplying the
logarithms by nonzero algebraic scalars gives the stated assertions.

Let $y=e^{2\ii\theta/b}$ and $z=y^a$. Since $z^b=\alpha^a$,
$\Q(z)$ contains $\alpha=y^b$. B\'ezout's identity gives
$\Q(z)=\Q(y)$. By Theorem~\ref{thm:power} the degree of $z$
over either $\Q$ or $\Q(\ii)$ is $bD$. Set
$u=(z+z^{-1})/2=\cos(2a\theta/b)$ and
$w=-\ii(z-1)/(z+1)=\tan(a\theta/b)$.
The arrows denote inclusions and the labels give the relative degrees.
\[
\begin{tikzcd}[ampersand replacement=\&,row sep=3.5mm,column sep=11mm,
    cells={font=\small},arrows={hook,draw=GAink,line width=.56pt},
    labels={font=\footnotesize,text=GAink}]
   \& \& \mathbb Q(z) \arrow[dr,"2"] \& \\
   \mathbb Q \arrow[r,"bD/2"] \&
   \mathbb Q(u) \arrow[ur,"2"] \arrow[dr,"2"'] \&
   \& \mathbb Q(\mathrm i,z)=\mathbb Q(\mathrm i,w) \\
   \& \& \mathbb Q(w) \arrow[ur,"2"'] \&
\end{tikzcd}
\]
Indeed $z$ is nonreal and quadratic over $\Q(u)$, so $u$ has degree
$bD/2$. Since $w$ is real and $\Q(\ii,w)=\Q(\ii,z)$, we get
$2[\Q(w):\Q]=2bD$. The remaining inclusion follows from
$u=(1-w^2)/(1+w^2)$.
\end{proof}

\subsection{Orthogonal polynomials}
Let $C_j^{(\lambda)}$ and $P_j^{(\alpha,\beta)}$ have the standard
Gegenbauer and Jacobi normalizations \cite{DLMF}. The parameter
$\lambda=2$ below lies outside the family $\lambda=r+1/2$ for
integral $r$ in \cite[Theorem~1.4]{ND}.
\begin{corollary}\label{cor:jacobi}
For $l,r\ge1$ and $\nu\in\{0,1\}$ the polynomials
\[
 P_l^{(3/2,\nu-1/2)}(T_r(X)),\qquad
 \left(\frac{C_{2l+\nu}^{(2)}(X)}{X^\nu}\right)\circ T_r(X)
\]
are irreducible over $\Q(\ii)$. The second assertion holds
equivalently with $U'_{2l+\nu+1}$ in place of $C_{2l+\nu}^{(2)}$.
\end{corollary}
\begin{figure}[!hb]
\centering
\begingroup
\newsavebox{\GAsix}\newsavebox{\GAtwo}
\newsavebox{\GAthree}\newsavebox{\GAone}
\pgfmathsetmacro{\gaArg}{acos(-2/3)}
\def\gaUnit{%
  \path[use as bounding box] (-1.36,-1.08) rectangle (1.36,1.56);
  \draw[GA light] (-1.1,0)--(1.1,0) (0,-1.1)--(0,1.1);
  \draw[GA line] (0,0) circle[radius=1];}
\def\gaPair#1{%
  \draw[GA guide] ({#1}:1)--({-(#1)}:1);
  \draw[fill=GAsea,draw=white,line width=.45pt] ({#1}:1) circle[radius=2.55pt];
  \draw[GA open] ({-(#1)}:1) circle[radius=2.12pt];}
\def\gaInterval{%
  \path[use as bounding box] (-1.36,.18) rectangle (1.36,-.82);
  \draw[GA line] (-1,0)--(1,0);
  \foreach \a in {-1,1}{
    \draw[GA light] (\a,.065)--(\a,-.065);
    \node[below=1pt,font=\scriptsize] at (\a,-.065) {$\a$};}}
\def\gaImage#1{\draw[GA point] ({cos(#1)},0) circle[radius=1.48pt];}
\sbox{\GAsix}{%
  \begin{tikzpicture}[x=16.5mm,y=16.5mm,text=GAink,font=\small]
    \gaUnit
    \node at (0,1.38) {$3z^6+4z^3+3=0$};
    \foreach \k in {0,1,2}{\gaPair{(\gaArg+360*\k)/3}}
  \end{tikzpicture}}%
\sbox{\GAtwo}{%
  \begin{tikzpicture}[x=16.5mm,y=16.5mm,text=GAink,font=\small]
    \gaUnit
    \node at (0,1.38) {$3z^2+4z+3=0$};

    \node[above left=-1pt,text=GAsea] at (\gaArg:1) {$\alpha$};
    \node[below left=-1pt,text=GAcopper] at (-\gaArg:1) {$\bar\alpha$};
    \draw[GAink!75,line width=.48pt] (0,0)--(\gaArg:1);
    \gaPair{\gaArg}
    \draw[GAink!75,line width=.48pt] (.30,0) arc[start angle=0,end angle=\gaArg,radius=.30];
    \node[font=\footnotesize] at ({\gaArg/2}:.57) {$2\delta$};
  \end{tikzpicture}}%
\sbox{\GAthree}{%
  \begin{tikzpicture}[x=16.5mm,y=16.5mm,text=GAink,font=\small]
    \gaInterval
    \foreach \k in {0,1,2}{\gaImage{(\gaArg+360*\k)/3}}
    \node at (0,-.64) {$3T_3(x)+2=0$};
  \end{tikzpicture}}%
\sbox{\GAone}{%
  \begin{tikzpicture}[x=16.5mm,y=16.5mm,text=GAink,font=\small]
    \gaInterval
    \gaImage{\gaArg}
    \node at (0,-.64) {$3x+2=0$};
  \end{tikzpicture}}%
\begin{tikzcd}[ampersand replacement=\&,column sep=16mm,row sep=8mm,
    cells={inner sep=0pt},arrows={draw=GAink,line width=.63pt},
    labels={font=\small,text=GAink}]
  \vcenter{\hbox{\usebox{\GAsix}}}
    \arrow[r,"z\,\mapsto\,z^3",yshift=-3.78mm] \arrow[d,"\tau"']
    \& \vcenter{\hbox{\usebox{\GAtwo}}} \arrow[d,"\tau"]\\
  \vcenter{\hbox{\usebox{\GAthree}}}
    \arrow[r,"T_3",yshift=5.28mm] \& \vcenter{\hbox{\usebox{\GAone}}}
\end{tikzcd}%
\endgroup
\caption{Cubing the filled and open points on the left gives
$\alpha=e^{2\mathrm i\delta}$ and $\bar\alpha$, respectively, for
$\delta$ as in Figure~\ref{fig:tables}. The projection $\tau$
identifies each dashed pair and turns cubing into $T_3(x)=4x^3-3x$.}\label{fig:roots}
\end{figure}
\begin{proof}
Set $n=2l+\nu+2$. The two elementary descriptions
\[
 s(X+1)^\nu P_n(X)=\sum_{j=0}^{n-2}(j+1)(n-1-j)X^j,\qquad
 \sum_{k\ge0}C_k^{(2)}(x)t^k=(1-2xt+t^2)^{-2}
\]
give, by coefficient comparison,
\[
 s(1+Z^2)^\nu P_n(Z^2)=Z^{n-2}C_{n-2}^{(2)}((Z+Z^{-1})/2).
\]
This is the identity of Beukers and Smyth \cite[\S5.6]{BS}
in the normalization $U'_{n-1}=2C_{n-2}^{(2)}$
\cite[(18.9.19)]{DLMF}.
By the quadratic transformations \cite[(18.7.15)--(18.7.16)]{DLMF},
division by $(1+Z^2)^\nu$ gives an identity in $Z^2$.
Replacing $Z^2$ by $Z^r$ yields, for some $c\in\Q^\times$,
\[
 P_n(Z^r)=c Z^{rl}P_l^{(3/2,\nu-1/2)}
       \left(T_r\left(\frac{Z+Z^{-1}}{2}\right)\right).
\]
The substitution uses $\tau(Z)=(Z+Z^{-1})/2$ and the identity
$\tau(Z^r)=T_r(\tau(Z))$, illustrated in Figure~\ref{fig:roots}.
A factor of degree $j$ of the first polynomial in the statement
would yield a factor of degree $2j$ on the left after multiplication
by $Z^j$. Theorem~\ref{thm:power} proves the first assertion.
The second is its case $2r$, up to a scalar, since $T_2(X)=2X^2-1$.
\end{proof}

\section{Constant angles and Mather's function}\label{sec:geometry}

\subsection{Planar Gutkin billiards}
Orient a regular convex $C^1$ Jordan curve counterclockwise. We say that
it has the \emph{Gutkin property} at $\delta\in(0,\pi/2)$ if the
inward ray making angle $\delta$ with the positive tangent at each
point meets the curve again with the terminal tangent turned by
$\delta$ from the ray. This extends the constant-angle invariant
circle of \cite[Definition~2]{G} to $C^1$ boundaries. Reversal exchanges $\delta$ and
$\pi-\delta$. We leave out the normal chords at $\pi/2$, which
give the classical constant-width problem.

\begin{theorem}\label{thm:tables}
A noncircular convex $C^1$ Jordan curve has the Gutkin property at
$\delta$ if and only if $\delta\in\ang_n$ for some $n\ge4$ and,
up to similarity, the curve in tangent angle $t$ is
\begin{equation}\label{eq:curve}
 z(t)=\int_0^t e^{\ii u}(1+\lambda\cos nu)\,du,
                 \qquad 0<\lambda\le1 .
\end{equation}
Both $n$ and $\lambda$ are unique. For $\lambda<1$ the curve is
analytic with positive curvature. For $\lambda=1$ it is
$C^{1,1/3}$ in arclength and is not $C^{1,\beta}$ for any
$\beta>1/3$. Its acute Gutkin angles are exactly $\ang_n$.
\end{theorem}

\begin{proof}
Push arclength forward under the oriented tangent angle to a
measure $\mu$ on $\T=\R/(2\pi\Z)$. A lift of the tangent angle is continuous
and nondecreasing with total increase $2\pi$. The only directions
with more than one point of contact correspond to line segments
and are at most countable. For almost every $t$, the points with
tangent angles $t-\delta,t+\delta$ are therefore unique. The
hypothesis makes the chord joining them parallel to $e^{\ii t}$.
Integrating the tangent and taking imaginary parts gives
\begin{equation}\label{eq:conv}
 \int_{(t-\delta,t+\delta)}\sin(u-t)\,d\mu(u)=0
 \quad\text{for almost every }t .
\end{equation}
This is the measure form of Gutkin's condition
\cite[Proposition~1]{G}. With $\widehat\mu(j)=(2\pi)^{-1}
\int_\T e^{-\ii ju}\,d\mu(u)$, Fubini gives $\ii J_j\widehat\mu(j)=0$,
where
\begin{equation}\label{eq:J}
 J_j=\int_{-\delta}^{\delta}\sin w\sin(jw)\,dw
 =\frac{2(\sin(j\delta)\cos\delta-j\cos(j\delta)\sin\delta)}{j^2-1}
 \quad(j\ge2).
\end{equation}
We write $J_j(\delta)$ when the argument varies. Also $J_0=0$,
$J_{-j}=-J_j$ and $J_1=\delta-\sin\delta\cos\delta>0$.
For $j\ge2$ we have $J_j=0$ exactly when $\delta\in\ang_j$.
This leaves at most one positive frequency $n$ in the support
of $\widehat\mu$. If none occurs, $\mu$ is uniform, so tangent angle is
proportional to arclength up to an additive constant and the curve
is a circle.
Uniqueness of Fourier coefficients of finite measures gives
\[
 d\mu=(c+u\cos nt+v\sin nt)\,dt,\qquad u^2+v^2\le c^2.
\]
There are no atoms, so the
boundary contains no segments. Integrating the tangent and adjusting
the scale, origin and rotation gives \eqref{eq:curve} with
$\lambda=\sqrt{u^2+v^2}/c$.

Conversely \eqref{eq:curve} closes by orthogonality and its density is
positive except possibly at isolated points. Every tangent is a
strict supporting line. Indeed, the signed distance of a later point
from the tangent at $t$ is the integral of
$\sin(u-t)(1+\lambda\cos nu)$ over the intervening arc. This is
positive up to a turn of $\pi$, and for longer arcs use the negative
of the integral over the complement. Thus the curve is simple and
strictly convex. In arclength its unit tangent is the continuous
function $e^{\ii t}$ of the inverse arclength parameter, even at
a zero of the density, by integration. Such zeros occur only when
$\lambda=1$ and are quadratic. There arclength varies cubically
with the angle, so the inverse has precisely H\"older exponent
$1/3$ (the integral over an interval of length $h$ near a zero is
bounded below by a positive multiple of $h^3$).

Finally, \eqref{eq:conv} now holds everywhere exactly when $J_n=0$.
The projection of the chord on $e^{\ii t}$ is positive since
$\cos w>0$ for $|w|\le\delta$. This verifies the directed angle
condition and identifies all acute angles. Uniqueness follows from
the nonconstant Fourier coefficients.
\end{proof}

\subsection{How many values of Mather's function control the area?}

Let $\Omega$ be a smooth convex table of positive curvature and perimeter
$2\pi$. We use the negative chord-length convention for the Birkhoff
billiard. Thus $-\beta_\Omega(p/q)$ is the maximum mean edge length of an
inscribed $q$-gon of winding number $p$, for $p/q$ in lowest terms.
One uses positively oriented arcs between successive vertices, of total
length $2\pi p$. Irrational arguments are obtained by continuity
\cite[pp.~11--12, Example~1]{BBS}. Put
\[
 \Delta_\Omega(\rho)=-2\sin(\pi\rho)-\beta_\Omega(\rho).
\]
Baranzini, Bialy and Sorrentino \cite[Theorem~4.1]{BBS} proved that
$\Delta_\Omega\ge0$ and that equality at $\rho\in(0,1/2)$ implies the Gutkin
property at $\pi\rho$. We give a quantitative refinement. For related
spectral rigidity questions restricted to ellipses see \cite{Fierobe}.

\begin{theorem}\label{thm:beta}
If $\Omega$ is not a disk, the zero set of $\Delta_\Omega$ in $(0,1/2)$ is empty
unless its boundary is \eqref{eq:curve} up to a rigid motion, with
$0<\lambda<1$. In that case the zero set is exactly $\ang_n/\pi$.

For any nonempty finite $S\subset(0,1/2)$ the following are equivalent.
\begin{enumerate}
\item There exists $c_S>0$ such that for every smooth table of
positive curvature and perimeter $2\pi$
\begin{equation}\label{eq:stability}
 \sum_{\rho\in S}\Delta_\Omega(\rho)\ge
 c_S\bigl(\pi-\operatorname{area}(\Omega)\bigr).
\end{equation}
\item There exist integers $a_\rho$, $\rho\in S$, with
\begin{equation}\label{eq:oddrelation}
 \sum_{\rho\in S}a_\rho\rho\in\Z,\qquad
 \sum_{\rho\in S}a_\rho\ \text{odd}.
\end{equation}
\end{enumerate}
If \eqref{eq:oddrelation} fails, the ratio of the two deficits
can tend to zero even along analytic tables converging to the disk
in $C^\infty$.
\end{theorem}

For instance, one value suffices precisely at a rational rotation
number of odd denominator. Two values at $\rho$ and $2\rho$ suffice
for every $0<\rho<1/4$, by taking coefficients $2,-1$.

\begin{proof}
Write $R(t)$ for the radius of curvature in tangent angle, of mean
one. For $0\le w\le\pi$, set
\[
 C(t,w)=\int_{-w}^w e^{\ii v}R(t+v)\,dv,\qquad
 A(t,w)=\int_{-w}^w R(t+v)\,dv .
\]
These are the chord, rotated by $-t$, and the corresponding arclength.
Throughout the proof $\delta=\pi\rho$.

\partitle{The lower bound}
Test the polygonal maximum on polygons with successive tangent angles
spaced by $2\delta$ and average over the starting angle. This gives
$-\beta_\Omega(\rho)\ge\langle |C(\cdot,\delta)|\rangle$, first
for rational $\rho$, then by continuity for every $\rho$. Here
$\langle\cdot\rangle$ denotes the mean in $t$. The mean of $C$ is
$2\sin\delta$, and $|C|\le\pi$ by the shorter arc bound. Hence
$|C|-\Re C\ge(\Im C)^2/(2\pi)$. Parseval and \eqref{eq:J} give
\begin{equation}\label{eq:beta}
 \Delta_\Omega(\rho)\ge
 \frac{1}{2\pi}\sum_{|j|\ge2}|J_j(\delta)|^2|\widehat R(j)|^2,
\end{equation}
as $\widehat R(\pm1)=0$ by closure. In particular equality with
the disk forces $\Im C(t,\delta)=0$ for all $t$.

\partitle{A bound for individual chords}
Introduce
\[
 H(t,w)=|C(t,w)|-\cos\delta\,A(t,w),\qquad
 H_0(w)=2\sin w-2w\cos\delta.
\]
Every global maximum of $H$ has $w=\delta$. Indeed it is positive,
since $\langle H(\cdot,\delta)\rangle\ge H_0(\delta)>0$, and the
boundary values at $0,\pi$ are nonpositive. At an interior maximum,
vary the two endpoints independently in arclength. The first
derivatives vanish precisely when the cosines of both angles with
the chord equal $\cos\delta$. Both angles lie in $(0,\pi)$ by strict
convexity and add up to $2w$. Thus $w=\delta$.

If the table has the Gutkin property then every pair with $w=\delta$
is critical. Hence $H(t,\delta)$ is constant and equals its mean
$H_0(\delta)$ since $C(t,\delta)$ is positive real. Summing
$H\le H_0(\delta)$ around any polygon of rational rotation number
$\rho'$ gives $-\beta_\Omega(\rho')\le H_0(\delta)+2\pi\rho'\cos\delta$.
Letting $\rho'\to\rho$ proves equality with the disk. Theorem~\ref{thm:tables}
now gives the assertion about the zero set.

\partitle{Sufficiency}
For the support function $h$ indexed by tangent angle we have
$h+h''=R$ and $2\operatorname{area}(\Omega)=\int_0^{2\pi}hR\,dt$.
Indeed the boundary point is $h$ times the outward normal plus $h'$
times the tangent. Fourier expansion yields
\begin{equation}\label{eq:area}
 \pi-\operatorname{area}(\Omega)
 =\pi\sum_{|j|\ge2}\frac{|\widehat R(j)|^2}{j^2-1}.
\end{equation}
By \eqref{eq:beta} it suffices to prove
\[
 \inf_{j\ge2}(j^2-1)\sum_{\rho\in S}|J_j(\pi\rho)|^2>0 .
\]
For a fixed $j$ simultaneous vanishing puts all $\pi\rho$ in
$\ang_j$, contrary to \eqref{eq:oddrelation} and
Theorem~\ref{thm:angles}. Along a sequence $j\to\infty$ convergence
to zero would force $\cos(j\pi\rho)\to0$ for every $\rho\in S$
by \eqref{eq:J}. But then $\prod_\rho e^{2\pi\ii j a_\rho\rho}=1$
would tend to $-1$.

\partitle{Necessity}
If \eqref{eq:oddrelation} fails, Kronecker's approximation theorem
\cite[Ch.~III, Theorem~IV]{Cassels} gives integers $j\to\infty$
such that $j\rho\to1/2$ modulo one simultaneously for $\rho\in S$.
Indeed every integer vector $a$ with $\sum a_\rho\rho\in\Z$
also satisfies $\sum a_\rho/2\in\Z$. We may take
absolute values of the approximating integers, and in case of
an exact hit all its positive odd multiples work.
In particular $jJ_j(\delta)\to0$ and $|\sin(j\delta)|\ge1/2$
eventually. Take the analytic tables given by \eqref{eq:curve} with $n=j$,
$R(t)=1+\lambda\cos(jt)$ and $\lambda=e^{-j}$.

We bound $H$ up to a difference of endpoint values, which cancels
in every polygonal sum. Define
\[
 K(w)=\int_{-w}^w(\cos v-\cos\delta)\cos(jv)\,dv .
\]
Integration by parts gives $K(\delta)=J_j(\delta)/j$. Since
$K'(w)=2(\cos w-\cos\delta)\cos(jw)$, we have
$|K(w)-K(\delta)|\le(w-\delta)^2$. Also
$\Im C(t,w)=-\lambda\sin(jt)J_j(w)$. For $w$ near $\delta$ the real
part of $C$ is bounded below by a positive constant, so
\[
 H(t,w)=H_0(w)+\lambda\cos(jt)K(w)
       +O_\delta\bigl(\lambda^2(J_j(\delta)^2+(w-\delta)^2)\bigr).
\]
Here we used $|J_j'(w)|\le2$. Subtract
\[
 B(t,w)=\lambda K(\delta)\cos(jt)\frac{\sin(jw)}{\sin(j\delta)} .
\]
Indeed $2\cos(jt)\sin(jw)=\sin(j(t+w))-\sin(j(t-w))$, so $B$
sums to zero around any polygon.
In $H-B$ the linear term in $\lambda$ is bounded in modulus by
$\lambda((w-\delta)^2+2|J_j(\delta)||w-\delta|)$.
For $|w-\delta|$ small, $H_0(w)\le H_0(\delta)-c_\delta(w-\delta)^2$
with $c_\delta>0$. Absorbing the quadratic errors and completing
the square gives, uniformly in $t$ and large $j$,
\[
 H(t,w)-B(t,w)\le H_0(\delta)+O_\delta(\lambda^2 J_j(\delta)^2).
\]
On the complement of this fixed neighborhood $H_0$ is strictly
below its maximum and $H-B$ converges uniformly to $H_0$. Summing around polygons and passing to the limit as above
gives $\Delta_\Omega(\rho)\ll_\delta\lambda^2J_j(\delta)^2$.
By \eqref{eq:area} the area deficit is $\pi\lambda^2/(2(j^2-1))$.
Their ratio tends to zero for every $\rho\in S$. The exponential
choice of $\lambda$ gives convergence in every $C^k$ norm.
\end{proof}

\section{Bicycle curves at fixed arc length}\label{sec:bike}

Return to the arclength parameter and notation of
Theorem~\ref{thm:bicycle}. In this problem the arc length $2\delta$
is fixed throughout the deformation.
In Wegner's perturbation calculation for floating bodies the
fraction of the perimeter varies already at second order
\cite[\S5, (89)]{Wegner}. For a discrete counterpart, Csik\'os
\cite[Theorems~2 and 3]{Cs} found second-order flexibility and
third-order rigidity for a class of regular bicycle polygons.

There are also global rigidity results at particular rational
fractions. For $1/3$ and $1/4$ see Bracho, Montejano and Oliveros
\cite[Theorem~5]{BMO} and Tabachnikov \cite[Theorems~5--6]{Tab}.
In the planar floating problem, the corresponding parameter is
the \emph{perimetral density}. For $1/5$ and $2/5$ see the
pentagonal carousels of Bracho, Montejano and Oliveros
\cite{BMO5} and the Fourier proof of Asipchuk and Kosmakov
\cite[Theorem~1]{AK}. Asipchuk, Kosmakov and Zatitskii treated
$1/6$ \cite[Theorem~1]{AKZ} and, under central symmetry,
$1/8$ and $3/8$ \cite[Theorem~1]{AKZ2}.

\subsection{The chord equation}
Write $f_\pm=f(t\pm\delta)$ and introduce
\[
 D_w f(t)=f(t+w)-\tfrac12(f_++f_-),\qquad
 \mathcal F(f)(t)=\int_{-\delta}^\delta\sin(w+D_w f(t))\,dw .
\]
Differentiation of the chord gives the identity
\begin{equation}\label{eq:Eprime}
 E_\delta'=4\sin\bigl(\delta+(f_+-f_-)/2\bigr)\mathcal F(f).
\end{equation}
Indeed the derivative of the chord is $2\ii e^{\ii(t+(f_++f_-)/2)}$
times the sine in \eqref{eq:Eprime}. For small $f$ the sine stays
positive. The constant-chord equation is thus $\mathcal F(f)=0$.

Put $c_j=\cos(j\delta)$ and $M_j(w)=e^{\ii jw}-c_j$.
The multiplier of $D_w$ is $M_j(w)$, so the linearization
$\mathcal L=\mathcal F'(0)$ has multipliers
\begin{equation}\label{eq:mult}
 L_j=\int_{-\delta}^\delta\cos w\,M_j(w)\,dw=jJ_j .
\end{equation}
The last identity follows by integration by parts. In particular
$L_{-j}=L_j$. Apart from the mean, the kernel is zero or consists
of just the two modes $\pm n$ with $\delta\in\ang_n$.
The same arithmetic condition thus selects the possible Fourier
modes in both chord problems. In the arclength problem it remains
to determine whether those modes persist beyond first order.

\subsection{Rational arc fractions}

\begin{proof}[Proof of Theorem~\ref{thm:bicycle}(i)]
Define the operators
\[
 Tf=\tfrac12(f_++f_-),\qquad
 Ku(t)=\int_{-\delta}^\delta e^{\ii w}u(t+w)\,dw .
\]
The multiplier of $K$ is $2\sin((j+1)\delta)/(j+1)$, interpreted as
$2\delta$ at $j=-1$. Thus $K:L^2(\T)\to H^1(\T)$ is bounded. If
$E_\delta$ is constant and $\|f\|_\infty$ is small, \eqref{eq:Eprime}
gives $\Im(e^{-\ii Tf}K(e^{\ii f}))=0$. Both $Tf$ and the argument
of $K(e^{\ii f})$ are close to zero. Consequently
\[
 Tf=\Im\log\frac{K(e^{\ii f})}{2\sin\delta}
    =\frac{\Re Kf}{2\sin\delta}
        + O_{H^1}\bigl(\|f\|_\infty\|f\|_{L^2}\bigr).
\]
Indeed the exponential remainder has $L^2$ norm
$O(\|f\|_\infty\|f\|_{L^2})$, and the logarithm remainder is
$O(\|f\|_{L^2}^2)$ in the algebra $H^1(\T)$. This also proves
$Tf\in H^1$ without differentiating $f$.
Since $\mathcal L f=\Re Kf-2\sin\delta\,Tf$, we obtain
\[
 \|\mathcal Lf\|_{H^1}\ll_\delta\|f\|_\infty\|f\|_{L^2}.
\]
If $\delta/\pi$ is rational, the irrationality argument in
Section~\ref{sec:angarith} excludes every nonzero mode from the kernel. Moreover $|L_j|\gg_\delta |j|^{-1}$
for $j\ne0$. Indeed $\cos(j\delta)$ takes only finitely many
values. Where it is nonzero \eqref{eq:J} bounds $|L_j|$ away from
zero for large $|j|$, and at its zeros
$|L_j|=2|j|\cos\delta/(j^2-1)$. Hence
$\|f\|_{L^2}\ll_\delta\|\mathcal Lf\|_{H^1}$ by the mean-zero
condition. For sufficiently small $\|f\|_\infty$ this forces $f=0$.
\end{proof}

\subsection{The resonant modes}

At a resonance the quadratic term creates a second harmonic.
Solving for it feeds a cubic term back into the original frequency.
In this subsection all integrals are over $[-\delta,\delta]$.
In the norm $\|f\|_0=\sum_j|\widehat f(j)|$ we have
\begin{equation}\label{eq:expansion}
 \mathcal F(f)=\mathcal L f
 -\tfrac12\int\sin w\,(D_w f)^2\,dw
 -\tfrac16\int\cos w\,(D_w f)^3\,dw+O(\|f\|_0^4).
\end{equation}
This follows from the algebra property and $\|D_w\|\le2$.

\begin{lemma}\label{lem:cubic}
Suppose $\delta\in\ang_n$ and $f$ has mean zero. Write
$f=z e^{\ii nt}+\bar z e^{-\ii nt}+g$ with
$\widehat g(\pm n)=0$. Along any sequence with $x=\|f\|_0\to0$,
$\|g\|_0=o(x^{3/2})$ and
$\widehat{\mathcal F(f)}(2n)=o(x^2)$, one has
\begin{align}
 \widehat g(2n)&=\frac{\ii z^2}{4n}+o(x^2),\label{eq:second}\\
 \widehat{\mathcal F(f)}(n)
 &=\cos(n\delta)\sin\delta\,\sin^2(n\delta)\,|z|^2z+o(x^3).
 \label{eq:cubic}
\end{align}
\end{lemma}
\begin{proof}
From $J_n=0$, \eqref{eq:J} and \eqref{eq:mult} one obtains
\[
 L_{2n}=\frac{8n^2\sin\delta\,\sin^2(n\delta)}{4n^2-1},\qquad
 \int\sin w\,M_n^2\,dw=\frac{\ii L_{2n}}{2n}.
\]
At $2n$, the nonlinear terms involving $g$ are $O(x\|g\|_0)=o(x^2)$.
Thus $L_{2n}(\widehat g(2n)-\ii z^2/(4n))=o(x^2)$, proving
\eqref{eq:second}.
For the $n$ coefficient the required integrals are
\[
 \int\sin w\,M_{-n}M_{2n}\,dw=-\frac{\ii c_n L_{2n}}{2n},
 \qquad
 \int\cos w\,M_n^2M_{-n}\,dw=-c_n L_{2n}.
\]
To verify the latter, expand the product and use
$\int\cos w\, e^{\ii jw}\,dw=L_j+2c_j\sin\delta$ and
$c_{2n}=2c_n^2-1$. In the quadratic term the sole interaction
linear in $g$ is between frequencies $-n$ and $2n$. The terms
quadratic in $g$ are $o(x^3)$. The cubic terms containing $g$ are $O(x^2\|g\|_0)=o(x^3)$.
Substituting \eqref{eq:second} therefore gives
\[
 \widehat{\mathcal F(f)}(n)
 =\left(-\frac{c_nL_{2n}}{8n^2}+\frac{c_nL_{2n}}2\right)
 |z|^2z+o(x^3),
\]
which is \eqref{eq:cubic}.
\end{proof}

This rules out any smooth deformation with a nonzero Taylor
coefficient, even without a uniform Fourier bound. Indeed,
let $f(t,u)$ be smooth in both variables, of mean zero in $t$, with
$f(t,0)=0$ and $\mathcal F(f(\cdot,u))=0$. If its first nonzero
coefficient in $u$ has order $s$, all coefficients of orders below
$2s$ lie in $\ker\mathcal L$ by \eqref{eq:expansion}. Hence a resonance
is necessary, $x\asymp |u|^s$ and $\|g\|_0=O(|u|^{2s})$ in the
notation of Lemma~\ref{lem:cubic}. Taylor expansion in this norm is
valid since it is bounded by a constant times the $C^2$ norm.
Equation~\eqref{eq:cubic} gives a contradiction.

\subsection{Control of the other frequencies}

\begin{lemma}\label{lem:BW}
If $\xi=e^{2\ii\delta}$ is algebraic, there is a constant
$C_\delta>0$ such that
\[
 |L_j|\ge\exp\bigl(-C_\delta\log^2(2+|j|)\bigr)
 \quad\text{whenever }L_j\ne0 .
\]
\end{lemma}
\begin{proof}
It suffices to take $j\ge2$. Put
\[
 \beta_j=\frac{\cos\delta+\ii j\sin\delta}
                 {\cos\delta-\ii j\sin\delta}
 =\frac{(\xi+1)+j(\xi-1)}{(\xi+1)-j(\xi-1)} .
\]
Then $\beta_j\in\Q(\xi)$, $|\beta_j|=1$ and
$h(\beta_j)=O_\delta(\log(2j))$ by the elementary height inequalities.
By \eqref{eq:J} and \eqref{eq:mult},
\[
 |L_j|=\frac{j|\cos\delta-\ii j\sin\delta|}{j^2-1}
                  |\xi^j-\beta_j|.
\]
Use principal logarithms and choose an integer $|k|\le j+1$ so that
$\Lambda=j\log\xi-\log\beta_j-2k\log(-1)$ has modulus at most $\pi$.
If $L_j\ne0$ then $\Lambda\ne0$. The main theorem of Baker and
W\"ustholz \cite{BW} gives $\log|\Lambda|\ge-C\log^2(2j)$.
Indeed the field and two of the logarithms are fixed, the third
has modified height $O_\delta(\log(2j))$, and the coefficients have
size $O(j)$. Now $|\xi^j-\beta_j|=|e^\Lambda-1|\ge2|\Lambda|/\pi$,
and the prefactor is at least $\sin\delta$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bicycle}(ii)]
Choose $A_\delta>7C_\delta$ with $C_\delta$ as in
Lemma~\ref{lem:BW}. Consider any sequence in the stated class with
$x>0$, $x\to0$ and $\osc E_\delta=O(x^3)$. The Fourier bound gives
$f\to0$ in $C^1$ by summing the tails of the differentiated series
uniformly. The reciprocal of the factor multiplying $\mathcal F(f)$
in \eqref{eq:Eprime} therefore tends to $1/(4\sin\delta)$ in $C^1$.
Integration by parts against $E_\delta-\min E_\delta$ gives,
uniformly in $j$,
\begin{equation}\label{eq:fixed}
 \widehat{\mathcal F(f)}(j)
 =\frac{\ii j}{4\sin\delta}\widehat E_\delta(j)
     +(1+|j|)\,o(x^3).
\end{equation}

Let $g$ be the sum of the Fourier modes of $f$ for which $L_j\ne0$.
Set $q_j=\log^2(2+|j|)$. By \eqref{eq:expansion}, \eqref{eq:fixed}
and Lemma~\ref{lem:BW} we have two bounds
\[
 |\widehat g(j)|\ll (1+|j|)e^{C_\delta q_j}x^2,\qquad
 |\widehat g(j)|\le M e^{-A_\delta q_j}.
\]
Take powers $7/8$ and $1/8$ respectively, multiply and sum. The
series converges since $A_\delta>7C_\delta$, so $\|g\|_0=O(x^{7/4})$.
Without a resonance we would have $g=f$, contradicting
$x>0$ for small $x$. Thus no sequence with bounded
$\osc E_\delta/x^3$ exists in that case. By uniqueness, $f-g=ze^{\ii nt}+\bar z e^{-\ii nt}$
for one $n$, with $2|z|\sim x$. Now \eqref{eq:fixed} at $2n$ allows
us to apply Lemma~\ref{lem:cubic}. Using \eqref{eq:fixed} again at $n$ gives
\begin{equation}\label{eq:amp}
 \frac{|\widehat E_\delta(n)|}{x^3}\longrightarrow
 b_\delta:=\frac{\sin^2\delta\,|\cos(n\delta)|\sin^2(n\delta)}{2n}>0 .
\end{equation}
For a real function $E$ we have $\pi|\widehat E(n)|\le\osc E$
when $n\ne0$. Indeed, subtract the midpoint of its range and test
against a cosine of suitable phase, whose mean absolute value is
$2/\pi$. For the infimum, along any sequence with bounded
$\Phi(x)/x^3$ choose curves with $\osc E_\delta\le\Phi(x)+x^4$.
The preceding argument gives the claimed lower limit, including
divergence in the nonresonant case.

\partitle{Sharpness}
Let $\delta\in\ang_n$ and start with
\[
 f_u(t)=u(e^{\ii nt}+e^{-\ii nt})
      +\frac{\ii u^2}{4n}(e^{2\ii nt}-e^{-2\ii nt}),\qquad u>0 .
\]
The tangent integrates to a closed curve by the $2\pi/n$-periodicity
of $f_u$, and $1+f_u'>0$ gives strict convexity for small $u$.
The correction cancels the quadratic term at $\pm2n$ by the
calculation leading to \eqref{eq:second}, and the constant quadratic
term vanishes by
oddness of $\sin w\,|M_n(w)|^2$. Thus $\mathcal F(f_u)=O(u^3)$.
By \eqref{eq:Eprime} and Taylor expansion,
\[
 E_\delta-\langle E_\delta\rangle=u^3 H(t)+O(u^4),
\]
where $H$ is a real trigonometric polynomial in $nt$ of mean zero
and $|\widehat H(n)|=8b_\delta$ by \eqref{eq:amp}, since $x\sim2u$.

Adding $u^3Q(t)$ to $f_u$ for any real mean-zero trigonometric
polynomial in $nt$ preserves closure and strict convexity for small
$u$. By \eqref{eq:Eprime} it changes $\widehat H(j)$ for $j\ne0$ by
$4\sin\delta\,L_j\widehat Q(j)/(\ii j)$. This multiplier respects
complex conjugation at opposite frequencies and is nonzero except
at $\pm n$. Hence we can replace $H$ by any such polynomial with
the same coefficient at $n$.
Write $\phi=\arg\widehat H(n)$ and take the Fej\'er means of
\[
 \frac{\pi}{2}|\widehat H(n)|\,\operatorname{sgn}\cos(nt+\phi)
\]
in the variable $nt$. Its coefficient at $n$ is $\widehat H(n)$,
since the first Fourier coefficient of $\operatorname{sgn}\cos v$ is
$2/\pi$.
The mean of order $k\ge1$ with weights $(1-|l|/(k+1))_+$ has no larger
oscillation, since its kernel $(k+1)^{-1}|\sum_{l=0}^k e^{\ii l v}|^2$
is nonnegative with mean one. Multiplication by $1+1/k$
restores the first harmonic. Fix $k$ before taking $u\downarrow0$.
The correction has finite spectrum, so the weighted norm is $O_k(u)$,
and $x=2u+O_k(u^2)$ assumes every sufficiently small positive
value by continuity.
Thus $\limsup_{x\downarrow0}\Phi(x)/x^3\le(1+1/k)\pi b_\delta$.
Letting $k\to\infty$ finishes the proof.
\end{proof}

\medskip

\partitle{Use of artificial intelligence}
OpenAI's ChatGPT and Codex were used in developing the
mathematical arguments and searching the literature. 

\newcommand{\doiurl}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\end{document}